\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace,longtable,xcolor}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Vacuum weak null singularities}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sobolev inextendibility and the sharp endpoint for bifurcate vacuum weak null singularities},
  pdfsubject={Sobolev inextendibility and the sharp endpoint for bifurcate vacuum weak null singularities},
  pdfkeywords={Weak null singularity, Sobolev inextendibility, characteristic initial data, strong cosmic censorship}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\R}{\mathbb R}

\newcommand{\diver}{\operatorname{div}}

\newcommand{\B}{\mathcal B}
\newcommand{\Hh}{\mathcal H}
\newcommand{\D}{\mathcal D}
\newcommand{\Wtwo}{C^0\cap W^{1,2}_{\loc}}
\allowdisplaybreaks[2]
\begin{document}
\title{Sobolev inextendibility and the sharp endpoint for bifurcate vacuum weak null singularities}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
We study future metric extensions of four-dimensional bifurcate vacuum developments in Luk's characteristic existence class. Under Luk's two almost-everywhere initial shear square-energy divergence assumptions, we exclude continuous future extensions with locally square-integrable Christoffel symbols in arbitrary smooth extension structures. This answers the question in his Remark~6 for the full bifurcate product with both initial divergences, in the future extension category. For $1<p\le2$, the corresponding initial $p$-energy divergences also obstruct future $C^0\cap W^{1,p}_{\loc}$ metric extensions. The proof uses a generatorwise optical energy transfer estimate with a density-adapted angular cone and nonlinear test weight. Every development in the existence class admits a future continuous $W^{1,1}_{\loc}$ metric extension. Explicit logarithmic initial shear profiles give actual vacuum developments with exact future Sobolev spectrum $\{1\}$. The geometric transfer theorem holds independently of the field equations in every finite screen dimension; non-vacuum models realize open and closed critical spectra below two. The vacuum application concerns singular characteristic data, not generic regular Cauchy data or the general Kerr interior.
\end{abstract}


\section{Main assertion and scope}
We use the notation of Luk \cite{Luk}, with $V=\underline u$, $U_*=u_*$ and $V_*=\underline u_*$. An extension is a smooth isometric embedding into a smooth manifold of the same dimension with a continuous nondegenerate Lorentzian metric and proper open image. A future extension has a nonempty timelike-accessible future boundary in the sense of \cite[Section 2]{Sbierski}. The regularity $W^{1,p}_{\loc}$ refers to the metric components in smooth charts of the extension manifold; the transition to the original optical coordinates is only required to be smooth on the original image. No vacuum equation or regularity of the original optical functions is imposed on the extension. We consider the entire open product
\[
 \B=(0,U_*)\times(0,V_*)\times\mathbb S^2
\]
obtained from the characteristic development, rather than a smaller strip with an artificial regular future side. Initial data at $u=0$ or $V=0$ are used as reference data, not as added future boundary points.

The strongest specialized conclusion is Corollary \ref{cor:vacuumendpoint}, realized by the explicit initial profiles in Proposition \ref{prop:logvacuum}: the future continuous Sobolev spectrum is exactly $\{1\}$. We first state the square-energy baseline, then its lower-exponent version. The endpoint conclusion uses the additional lower-exponent radiation assumptions and the extension construction in Proposition \ref{prop:vacuumw11}.

\begin{theorem}\label{thm:main}
Let $(\B,g)$ be the smooth interior of a vacuum characteristic development satisfying the hypotheses and smallness regime of \cite[Theorems 2 and 5]{Luk}. Assume both generatorwise hypotheses of \cite[Theorem 4]{Luk}, namely
\begin{equation}\label{eq:divergence}
 \int_0^{V_*}|\hat\chi(0,V,y)|^2\dd V=\infty,
 \qquad
 \int_0^{U_*}|\widehat{\underline\chi}(u,0,y)|^2\dd u=\infty
\end{equation}
for almost every initial generator on each of the respective initial null hypersurfaces, with respect to the initial angular area measure. Then the entire open product admits no future $\Wtwo$ metric extension, with arbitrary smooth extension structure. In fact the same proof requires only square-integrability of the original-side connection coefficients in a relatively compact candidate future graph chart.
\end{theorem}

The result concerns the future of the bifurcate characteristic product, not its past. Luk's Theorem 3 gives continuous extensions, and his Theorem 4 proves non-square-integrability in the reference differentiable structure. His Remark 6 raises the question of continuous extensions with square-integrable Christoffel symbols in other differentiable structures. Theorem \ref{thm:main} gives a negative answer to this extension question in the future bifurcate setting in which both of his generatorwise assumptions hold. In particular, an obstruction in a single reference coordinate system does not by itself prove this result: a transition map need not have bounded derivatives near the singular boundary.

\begin{corollary}\label{cor:higherp}
Under the hypotheses of Theorem \ref{thm:main}, no future continuous nondegenerate metric extension belongs to $W^{1,p}_{\loc}$ for any $2\le p\le\infty$. The obstruction also applies when only the original-side connection is in $L^p$ in a relatively compact future graph chart.
\end{corollary}
\begin{proof}
Such a chart has finite coordinate and metric volume, with comparable densities. Hence $L^p\subseteq L^2$ for $p\ge2$. For a continuous nondegenerate $W^{1,p}$ metric the inverse metric is bounded on the chart, so the coordinate formula for the connection gives $\Gamma\in L^p$. Theorem \ref{thm:main} applies.
\end{proof}

\begin{theorem}\label{thm:mainp}
Let $(\B,g)$ satisfy the characteristic existence and regularity hypotheses of Theorem \ref{thm:main}, and fix $1<p\le2$. Suppose the initial generatorwise assumptions are
\begin{equation}\label{eq:divergencep}
 \int_0^{V_*}|\hat\chi(0,V,y)|^p\dd V=\infty,
 \qquad
 \int_0^{U_*}|\widehat{\underline\chi}(u,0,y)|^p\dd u=\infty
\end{equation}
for almost every generator on each respective initial null hypersurface. Then there is no future continuous extension with original-side connection in $L^p$ in a relatively compact future graph chart. In particular there is no future $C^0\cap W^{1,s}_{\loc}$ metric extension for any $p\le s\le\infty$.
\end{theorem}
For $p=2$ this recovers Theorem \ref{thm:main}. For $p<2$, \eqref{eq:divergencep} is an additional radiation assumption: divergence of an $L^2$ integral does not imply divergence of its $L^p$ counterpart. The proof is given after the source verification.

In his ICM 2022 survey \cite[Section~2.2, p.~4126]{LukICM}, Luk discusses the stronger expectation that weak null singularities are not extendible in $W^{1,p}$ for any $p>1$. Theorem \ref{thm:mainp} provides a sufficient generatorwise condition for this type of obstruction at a prescribed exponent $1<p\le2$. Together with Proposition \ref{prop:vacuumw11}, it yields the exact endpoint spectrum $\{1\}$ in Corollary \ref{cor:vacuumendpoint}, under the additional sequence of initial energy divergences specified there. Proposition \ref{prop:logvacuum} realizes these hypotheses within the vacuum characteristic existence class. The endpoint result thus establishes the future continuous Sobolev inextendibility predicted in the survey for these developments, while also identifying a regularity at which extension is possible. It is not a claim about all weak null singularities.

\subsection*{Relation to earlier work}
Sbierski \cite{SbierskiCurv} establishes a curvature-based obstruction to locally Lipschitz extension of weak null singularities without symmetry assumptions and identifies inextendibility at finite Sobolev exponents as a further problem. A Lipschitz obstruction alone does not imply a $W^{1,2}_{\loc}$ obstruction. Cameron--Sbierski \cite[Theorem~1.1]{CS} establish finite-exponent Sobolev inextendibility using divergence of the transverse area-radius derivative. Their local theorem assumes strongly spherically symmetric extensions and local $C^0$-equivalence to a reference extension; their black-hole applications separately rule out the relevant inequivalent extensions. In particular, their results establish optimality of first-order integrable extensions in the symmetry-preserving category for the models considered there. Their corner example in Section~3.3 illustrates the importance of the boundary identification issue.

Here the geometric transfer theorems (Theorems \ref{thm:local}--\ref{thm:localp} and \ref{thm:geometric}) require neither spherical symmetry nor a prescribed boundary identification. Instead, the observer and volume estimates, combined with the optical current, transfer generatorwise energy divergence to an obstruction in a candidate extension chart. The hypotheses and the spacetime classes differ from those of \cite{CS}; the two results are not assertions of general inclusion between these classes.

Luk--Sbierski \cite{LS} and Gurriaran \cite{Gurriaran} obtain Lipschitz inextendibility results at weak null singularities in dynamical rotating vacuum black-hole settings under appropriate decay assumptions. In the Einstein--Vlasov setting, Shen--Song--Wan \cite{SSW} extend the characteristic construction of weak null singularities without symmetry assumptions, showing failure of square-integrability of the connection in the original double-null coordinates for singular data and Lipschitz inextendibility under further curvature assumptions. The present problem is different: it concerns arbitrary future extension structures of the full bifurcate product of \cite{Luk}, under initial generatorwise shear-energy conditions, and includes the locally square-integrable connection class. The hypotheses are singular characteristic data; a generic regular Cauchy-data result for rotating black holes would require separate evolution and boundary coverage theorems.

\subsection*{Proof architecture}
There are four separate issues. First, integrable optical envelopes give finite limiting momenta for almost every timelike chart observer. Second, volume comparison excludes a positive-measure family at the double corner and makes the angular endpoint distribution absolutely continuous. Third, an optical current tangent to the singular levels tests the energy without differentiating a late-time cutoff; a density-adapted angular test handles concentration. We first give the quadratic argument and then prove its nonlinear-weight extension to $1<p\le2$ in Theorem \ref{thm:localp}. Fourth, the vacuum cross equations transport the initial optical norm across each compact opposite strip. The geometric steps are collected in Theorem \ref{thm:geometric}; Section \ref{sec:source} supplies the vacuum PDE inputs. The exact spectra in Proposition \ref{prop:logspectra} are separate, fully explicit geometric applications.

\section{Optical geometry and candidate observers}\label{sec:geometry}
For Sections \ref{sec:geometry}--\ref{sec:transfer}, let $F$ be a compact smooth manifold without boundary of any fixed dimension $m\ge1$, with a smooth auxiliary metric $h$ and its volume measure $\mu_h$. Assume $0<U_*,V_*<\infty$. The spacetime dimension is $m+2$; the vacuum application has $m=2$ and $F=\mathbb S^2$. Use increasing optical functions $u,V$. The reference metric in the one-shift gauge is
\begin{equation}\label{eq:metric}
 g=-2a\,\dd u\,\dd V+\gamma_{AB}(\dd y^A-s^A\dd u)(\dd y^B-s^B\dd u),
 \quad a>0.
\end{equation}
Here $g_{uV}=-a$. Set $P=\partial_u+s^A\partial_A$, $K=a^{-1}P=-\nabla V$, $L=\partial_V=-a\nabla u$, and let $\Hh$ denote the tangent planes to the screens. Thus $g(K,L)=-1$, $K(V)=L(u)=0$, $K(u)=a^{-1}$ and $L(V)=1$. Write $B$ and $C$ for the symmetric screen endomorphisms $X\mapsto (\nabla_XK)_{\Hh}$ and $X\mapsto (\nabla_XL)_{\Hh}$. Let $D$ be the metric connection on the screen bundle obtained by projection of the spacetime connection. Define $\alpha=-L\log a$, $\theta=\nabla_KL$, and the screen one-form $\tau$ by $\nabla_XK=\tau(X)K+BX$ for screen vectors $X$. The optical identities yield
\begin{equation}\label{eq:frame}
 \begin{gathered}
 \nabla_KK=0,\quad \nabla_LL=-\alpha L,\quad
 \nabla_XL=-\tau(X)L+CX,\\
 \nabla_LK=\alpha K-\tau^\sharp,\qquad \nabla_KL=\theta\in\Hh.
 \end{gathered}
\end{equation}
For example $K$ is an affine null gradient; the symmetry of its Hessian determines the screen component of $\nabla_LK$. The other components follow from the null normalizations. These identities do not use the field equations. One can exchange $u,V$ by replacing $(K,L)$ with $(a^{-1}L,aK)$; the formulas are intrinsic to optical functions and apply also in the resulting other-shift convention.
For precision, in the original gauge the exchanged pair $K'=a^{-1}L=-\nabla u$, $L'=aK$ satisfies $K'(u)=L'(V)=0$, $L'(u)=1$ and $K'(V)=a^{-1}$. Its optical data are
\[
 B'=a^{-1}C,\quad C'=aB,\quad
 \tau'=-\tau-\dd_{\Hh}\log a,\quad \theta'=-\tau^\sharp,
 \quad \alpha'=-aK(\log a).
\]
Indeed $\nabla_X(a^{-1}L)=(-\tau(X)-X\log a)K'+a^{-1}CX$ and $\nabla_{K'}L'=\nabla_LK+(L\log a)K=-\tau^\sharp$. The remaining identities follow from $K'$ being an affine null gradient and the normalizations. The screen and its projected connection have not changed. In particular the divergence calculation, whose only longitudinal derivatives are in $K'$ and whose temporal cutoff is a function of $u$, applies in the original smooth coordinates even though the shift is in the opposite metric slot. The global observer lemma may be used in the original frame before this exchange.

Assume $a,a^{-1},s$ are uniformly bounded and $c h\le\gamma\le C_0 h$, and suppose
\begin{equation}\label{eq:global}
 |\tau|+|\theta|\le C_0,\quad |B|\le H_u(u),\quad |C|+|\alpha|\le H_V(V),
 \qquad H_u,H_V\in L^1
\end{equation}
on the full product. All norms of screen tensors are taken with $\gamma$ unless specified. In particular the spacetime volume is uniformly comparable to $\dd u\dd V\dd\mu_h$.

\begin{lemma}\label{lem:momentum}
Suppose a continuous extension has a relatively compact future graph chart with a below-graph open cylinder $\D=\{(t,z):z\in O,\ t_0<t<f(z)\}$ in the original image, where $f$ is Lipschitz, $O\subset\R^{m+1}$ is bounded, and $\partial_t$ is uniformly timelike. Suppose its original-side connection coefficients $\Gamma$ are in $L^1(\D)$. On almost every vertical observer the reference velocities $\partial_t u,\partial_t V$ are positive and bounded above and away from zero, and the angular speed is bounded. The bounds can depend on the vertical; on countably many measurable subfamilies exhausting the good verticals they can be taken uniform.
\end{lemma}
\begin{proof}
The chart can be chosen using the future boundary graph theorem for globally hyperbolic spacetimes \cite[Proposition 2.6]{Sbierski}; shrink so that $f-t_0$ has positive lower bound on a smaller open base. Define $T=\lambda^{-1}\partial_t$, $\lambda=\sqrt{-g_{tt}}$, and $A_T=\nabla_TT$. The observer norm $|X|_T^2=g(X,X)+2g(X,T)^2$ and its tensor norms are uniformly equivalent to coordinate norms on the chart. By metric compatibility, $|\partial g|\le c|\Gamma|$ on the original side; differentiating $\lambda$ gives $|\nabla T|_T\le c|\Gamma|$. Fubini applied directly to $\Gamma\in L^1$ gives $\int|A_T|_T\dd\tau_T<\infty$ on almost every vertical, where $\dd\tau_T=\lambda\dd t$. In particular the lemma applies under $\Gamma\in L^p$ for any $p\ge1$, since the chart has finite volume.

Put $b=-g(K,T)=T(V)$, $\bar b=-g(L,T)=aT(u)$ and $w=T_{\Hh}$. Then
\[
 T=\bar b K+bL+w,\quad b,\bar b>0,\qquad 2b\bar b=1+|w|^2.
\]
Differentiating the two momenta and applying \eqref{eq:frame} gives
\begin{align*}
 T\log b&=\alpha b+2\tau(w)-B(w,w)/b-g(K,A_T)/b,\\
 T\log\bar b&=-\alpha b-(\theta^\flat+\tau)(w)-C(w,w)/\bar b-g(L,A_T)/\bar b.
\end{align*}
Here $B(w,w)=g(Bw,w)$. Since $|w|\le b+\bar b$, $|w|^2/b\le2\bar b$ and $|w|^2/\bar b\le2b$, and since the rest-space projections of $K,L$ have norms $b,\bar b$, respectively, we obtain
\[
 |T\log b|+|T\log\bar b|
 \le c\big((1+H_u(u))T(u)+(1+H_V(V))T(V)+|A_T|_T\big).
\]
Integrate along the strictly increasing optical coordinates using \eqref{eq:global}. In detail, on a vertical starting at a common regular time $t_0$, the two reference contributions to the integrated logarithmic inequality are at most $C(U_*+V_*+\|H_u\|_{L^1}+\|H_V\|_{L^1})$, independently of the vertical. The acceleration contribution is at most $C\int_{t_0}^{f(z)}|\Gamma(t,z)|\dd t$ by $\dd\tau_T=\lambda\dd t$ and the chart bounds. On a compact base subbox the starting momenta have uniform upper and positive lower bounds. Thus the linewise bounds can be chosen between $c\exp(-C\int |\Gamma|\dd t)$ and $C\exp(C\int |\Gamma|\dd t)$, with fixed $c,C>0$; this is a line-dependent estimate, not a uniform boost estimate on an open boundary neighborhood. For a compact base subbox $Q$, the observer budget $a_Q(z)=\int_{t_0}^{f(z)}|\Gamma(t,z)|\dd t$ is measurable by Tonelli after extension by zero to the bounded chart cylinder. If $1\le p<\infty$ and $\Gamma\in L^p$, then, with $T_Q=\sup_{z\in Q}(f(z)-t_0)<\infty$,
\[
 \int_Q a_Q(z)^p\dd z\le T_Q^{p-1}\int_{\{z\in Q,\ t_0<t<f(z)\}}|\Gamma|^p\dd t\dd z
 \le C T_Q^{p-1}\int_{\D}|\Gamma|^p\dd\mu_g.
\]
For $p=\infty$ the analogous essential bound is $T_Q\|\Gamma\|_\infty$. In particular the linewise bounds are uniform on each measurable budget sublevel, which exhausts almost every vertical. This estimate is not an assertion of a uniform bound on all verticals. Both log momenta have finite total variation and finite real limits. Hence $b,\bar b$ stay in positive compact ranges on each good vertical, and normalization bounds $w$. Equation \eqref{eq:metric} and the shift bound give the coordinate angular speed bound. The lapse $\lambda$ is bounded above and below. Selecting common bounds and common starting intervals by countable exhaustion gives the assertion.
\end{proof}

\begin{lemma}\label{lem:labels}
Under \eqref{eq:global}, a future candidate chart as in Lemma \ref{lem:momentum} has, after restriction to a positive-measure uniform family $E$, either $V\to V_*$ with $u$ eventually in a compact interior interval, or the exchanged situation. On such a family approaching the $V$-face suppose $Y(u,V,y)$ is an initial angular label with $K Y=0$, uniformly Lipschitz in all reference coordinates on the chosen larger compact opposite strip, with angular slice maps uniformly bi-Lipschitz relative to $h$. Then, at each sufficiently late common $V$-level,
\begin{equation}\label{eq:labels}
 d_h(Y(V,z),Y_\infty(z))\le c_E(V_*-V),\qquad
 \nu=(Y_\infty)_*(\mathbf 1_E\dd z)\le c_E\dd\mu_h,
 \quad \nu(F)=|E|>0.
\end{equation}
\end{lemma}
\begin{proof}
The full reference product is globally hyperbolic: both optical coordinates are nondecreasing on future causal curves (strictly increasing on timelike curves), and a causal diamond between interior points stays in a compact interior product times $F$. In fact $g^{-1}(\dd(u+V),\dd(u+V))=-2/a<0$. On a compact interior product the causal inequality bounds the angular speed relative to $u+V$: $|\dot y-s\dot u|_\gamma^2\le2a\dot u\dot V$ and $0\le\dot u,\dot V\le\dot u+\dot V$. Parametrization by $u+V$ gives uniform Lipschitz bounds. The limit curve theorem gives closed diamonds, hence compact diamonds in the indicated compact product, and the temporal function gives strong causality. The future graph chart theorem applies. In fact every vertical, even before applying the connection estimate, has reference endpoint limits. Monotonicity and the bounded widths give $u_\infty,V_\infty$. The uniform metric comparison and shift bound give, on any future causal segment, $d_h(y_1,y_2)\le C(\Delta u+\sqrt{\Delta u\Delta V})$ by integrating the preceding causal inequality and using Cauchy--Schwarz. Its remaining angular travel tends to zero, so compactness gives an angular limit. The limits cannot all be interior, by continuity of the embedding and the Hausdorff property of the extension; the two lower endpoints are avoided by monotonicity. Only the following quantitative corner exclusion uses the almost-everywhere speed bounds. If a positive-measure uniform family reached both upper endpoints, its terminal time band of width $\epsilon$ would have chart volume at least $c|E|\epsilon$. The speed bounds place its reference image in $\{U_*-u\le c_E\epsilon,\ V_*-V\le c_E\epsilon\}\times F$, of volume at most $c'_E\epsilon^2$. This contradicts the volume-preserving embedding. More explicitly, the almost-everywhere linewise bounds are exhausted by integer bounds on the two speeds and their reciprocals, with a common terminal chart-time length and compact base margins. The corner volume contradiction applies on each member of this countable exhaustion, so the entire corner set has base measure zero, not only its intersection with a single selected family. The remaining good verticals are exhausted by the two open-face families with fixed compact opposite-coordinate margins and common late transverse ranges. Thus one open face has a positive-measure uniform family, selected with fixed chart and reference margins and a common late transverse range.

On this family the bounds $c_E^{-1}\le\partial_t V\le c_E$ and the upper bounds on the other velocities give the rate in \eqref{eq:labels}. To show measure domination, for nonnegative continuous $j$ on $F$ and nonnegative smooth compact temporal test $\eta(V)$, substitute $t\mapsto V$ on the family and use the chart volume density bounded below and $\partial_t V\le c_E$. Injectivity and the reference product volume bound, followed by the slice measure comparison for $Y$, give
\[
 \int\eta(V)\int_E j(Y(V,z))\dd z\dd V
 \le c_E\int \eta(V)\int_F j\dd\mu_h\dd V.
\]
More explicitly, write $\omega(t,z)\dd t\dd z$ for candidate metric volume. On the late selected tube the measure in $(V,z)$ is exactly
\[
 \frac{\omega(t(V,z),z)}{\partial_t V(t(V,z),z)}\dd V\dd z.
\]
Its density is bounded above and below by positive constants on that tube. No such bound is asserted on the whole overlap outside the selected family. The lower bounds for nonnegative principal terms follow by restriction to this tube; the upper slice bound follows by enlarging to the fixed reference strip. Neither operation requires a Jacobian for the terminal label map. For measurability, on the smooth below-graph domain the change $(t,z)\mapsto(V(t,z),z)$ is a smooth local diffeomorphism with strictly positive time derivative and is injective on each vertical. Its inverse on its open image is smooth. Restriction to the measurable family and to common late levels therefore gives measurable slice labels; their terminal limits are measurable as limits along a fixed sequence of regular levels. The one-dimensional substitution and Fubini are legitimate for this restricted family, even if its spatial parameter set is not open. Choose a countable uniformly dense set in the nonnegative continuous tests on the compact screen. Positivity and the uniform total mass bound extend the slice inequality from this set to every such test outside a single null set of levels. Pass to a sequence of these levels tending to $V_*$; the rate and dominated convergence give the inequality for all nonnegative continuous tests, hence domination of the pushforward as finite Borel measures by regularity. No terminal map of the entire extension is assumed.
\end{proof}

\section{An angular density test}\label{sec:cone}
The following elementary lemma handles concentration on arbitrarily small angular sets. A mere angular first moment of the radiation is not enough to infer its generatorwise square-energy divergence.

\begin{lemma}\label{lem:cone}
Let $F$ be a compact Riemannian $m$-manifold with volume measure $\mu$, and let $\nu$ be a nonzero finite measure absolutely continuous with respect to $\mu$. Given a measurable positive-volume set $Y_0$ on which $\dd\nu/\dd\mu\ge d_0>0$, there is a compact positive-volume $J\subset Y_0$ and constants $r_0,c>0$ such that $\mu(Y_0\cap B(y,r))\ge c\mu(B(y,r))$ for all $y\in J$, $0<r\le r_0$. Let $F_0(V,y)\ge0$ be continuous on regular compact products, with $F_0\le c_0M(V)$ and $\operatorname{Lip}_y F_0\le c_0M(V)$, where $M\ge1$ is locally bounded and continuous. For a fixed sufficiently large $\Lambda$ set
\begin{equation}\label{eq:cone}
 \varphi(V,y)=\max_{x\in J}(F_0(V,x)-\Lambda M(V)d_h(x,y))_+.
\end{equation}
Then $0\le\varphi\le F_0$, $\varphi=F_0$ on $J$, $\operatorname{Lip}_y\varphi\le\Lambda M$, and for every regular $V$,
\begin{equation}\label{eq:dual}
 \int_F\varphi^2\dd\mu\le c_1\int_F F_0\varphi\dd\nu,
\end{equation}
where the constant is independent of $V$.
\end{lemma}
\begin{proof}
Take a Borel representative of $Y_0$, changing it on a $\mu$-null set if necessary, and use the stated lower bound for $\nu$ there in the almost-everywhere sense. By the differentiation theorem almost every point of $Y_0$ has density one. The sets on which the density is at least $1/2$ for every radius less than $1/n$ exhaust these density-one points. They are measurable: the inequalities may first be tested on rational radii and then extended by continuity of ball measures at sufficiently small radii (in the fixed compact Riemannian manifold). Choose a member of positive volume and a compact positive-volume subset $J$ by inner regularity. Reduce $r_0$ below the uniform small-ball comparability radius so that $\mu(B(y,5r))\le C\mu(B(y,r))$ and $\mu(B(y,r/2))\ge c\mu(B(y,r))$ for $0<r\le r_0$. In particular the density lower bound applies to the half-balls even when their radii vary with $V$. The maximum defining $\varphi$ is attained on the fixed compact $J$. It is jointly continuous on every compact regular time interval times $F$, since the continuous integrand on the compact parameter product is uniformly continuous; hence its slice tests and integrals are measurable without selecting maximizers or coverings in time. The first assertions about $\varphi$ follow by Lipschitz comparison and compactness. Fix $V$. For each $x\in J$ with $F_0(V,x)>0$ use the ball of radius $F_0(V,x)/(\Lambda M(V))$; choose $\Lambda\ge10c_0$ also large enough to ensure the radii are at most $r_0$. The fivefold covering lemma supplies disjoint balls $B_i$ whose fivefold enlargements cover $\{\varphi>0\}$. Put $f_i=F_0(V,x_i)$. On $5B_i$, $F_0\le2 f_i$, so $\int\varphi^2\dd\mu\le C\sum_i f_i^2\mu(B_i)$. On $\frac12B_i$, $F_0\ge\varphi\ge f_i/2$. The density inequality and the lower bound on $\dd\nu/\dd\mu$ on $Y_0$ imply $\nu(Y_0\cap\frac12B_i)\ge c'\mu(B_i)$. Therefore each $f_i^2\mu(B_i)$ is at most a constant times $\int_{Y_0\cap\frac12B_i} F_0\varphi\dd\nu$. Sum the disjoint integrals. No measurable selection of the balls in $V$ is needed: the continuous cone formula is the test itself. The constants may depend on $m,h,J,d_0,r_0$, but not on $V$.
\end{proof}

\begin{lemma}\label{lem:coneweight}
Fix $1<p\le2$, write $p'=p/(p-1)$, and define for $t\ge0$
\begin{equation}\label{eq:weightp}
 A_p(t)=\frac{t}{(1+t)^{2-p}},\qquad G_p(t)=tA_p(t).
\end{equation}
Then $A_p$ is increasing, $0<A_p'(t)\le1$, and
\begin{equation}\label{eq:weightinequalities}
 \begin{gathered}
 A_p(t)\le\min\{t,t^{p-1}\},\qquad A_p(t)^{p'}\le G_p(t),\\
 G_p(2t)\le4G_p(t),\qquad G_p(t/2)\ge\tfrac14G_p(t),\qquad
 t^p\le1+2^{2-p}G_p(t).
 \end{gathered}
\end{equation}
For the cone $\varphi$ and measure $\nu$ of Lemma \ref{lem:cone},
\begin{equation}\label{eq:weighteddual}
 \int_F A_p(\varphi)^{p'}\dd\mu
 \le\int_FG_p(\varphi)\dd\mu
 \le C\int_F F_0 A_p(\varphi)\dd\nu.
\end{equation}
The constant depends on the same fixed density data as in that lemma and is independent of the regular level $V$.
\end{lemma}
\begin{proof}
Differentiation gives
\[
 A_p'(t)=\frac{1+(p-1)t}{(1+t)^{3-p}}\in(0,1].
\]
The bounds $A_p(t)\le t$ and $A_p(t)\le t^{p-1}$ follow from $1+t\ge1$ and $1+t\ge t$. The latter gives
$A_p(t)^{p'}=A_p(t)A_p(t)^{1/(p-1)}\le tA_p(t)$.
The two doubling inequalities follow directly from $G_p(t)=t^2/(1+t)^{2-p}$. For $t\le1$ the last inequality is immediate; for $t\ge1$, $G_p(t)\ge2^{p-2}t^p$.

Use exactly the disjoint balls $B_i$ with amplitudes $f_i$ in the proof of Lemma \ref{lem:cone}. On $5B_i$, $\varphi\le2f_i$, hence $G_p(\varphi)\le4G_p(f_i)$. On $\tfrac12B_i$, both $F_0$ and $\varphi$ are at least $f_i/2$, so $F_0A_p(\varphi)\ge G_p(f_i/2)\ge G_p(f_i)/4$. The same density comparison on the half balls and volume comparison on the fivefold balls prove the last inequality of \eqref{eq:weighteddual}. The first follows pointwise from \eqref{eq:weightinequalities}. No derivative of $F_0^{p-1}$ is used; the regular weight has a bounded derivative even at zero.
\end{proof}

\section{Direct optical energy transfer}\label{sec:transfer}
We state the local estimate independently of the vacuum equations. On a compact interior opposite strip near the $V$-face suppose the product and observer hypotheses of Section \ref{sec:geometry} hold, and assume in addition
\begin{equation}\label{eq:local}
 \begin{gathered}
 |B|+|\tau|+|\theta|\le c,\quad |D_K C|\le c(1+|C|),\quad
 \int |D_{\Hh} C|\dd\mu_g<\infty,\\
 F_0(V,Y)\le c(1+|C|),\quad F_0(V,\cdot)\le c M(V),\quad
 \operatorname{Lip}_y F_0(V,\cdot)\le c M(V),\\
 \int^{V_*} M(V)\dd V<\infty,\qquad
 \int^{V_*}(V_*-V)M(V)^2\dd V<\infty.
 \end{gathered}
\end{equation}
The integral over the strip is in the reference spacetime volume. The label $Y$ satisfies the hypotheses of Lemma \ref{lem:labels}. The last time moment is automatic if $M$ is nondecreasing. More precisely, on any late interval $(V_0,V_*)$,
\begin{equation}\label{eq:momentbound}
 \int_{V_0}^{V_*}(V_*-V)M(V)^2\dd V
 \le \int_{V_0}^{V_*}M(V)\int_V^{V_*}M(t)\dd t\dd V
 =\frac12\left(\int_{V_0}^{V_*}M(V)\dd V\right)^2.
\end{equation}
The inequality follows from $(V_*-V)M(V)\le\int_V^{V_*}M$. Thus the monotone source envelope imposes no additional moment assumption. No derivative in the $L$ direction of $C$ or $F_0$ is needed.

\begin{theorem}\label{thm:local}
Under \eqref{eq:local}, in a candidate chart with $\Gamma\in L^2$, every uniform localized positive-measure crossing family with fixed chart and reference margins and terminal label measure $\nu$ as in \eqref{eq:labels} satisfies
\begin{equation}\label{eq:necessary}
 \int^{V_*}F_0(V,y)^2\dd V<\infty\quad\text{for $\nu$-almost every $y$.}
\end{equation}
More quantitatively, for each positive-volume $Y_0$ with $\dd\nu/\dd\mu_h\ge d_0$ there exists a compact positive-volume $J\subset Y_0$ and a fixed tested region $D$ in the chart such that, for every nonnegative smooth compact temporal cutoff $0\le\eta\le1$ supported in the common late range,
\begin{equation}\label{eq:quant}
 \int\eta(V)\int_J F_0(V,y)^2\dd\mu_h\dd V
 \le C_{E,J,d_0}\left(1+\int_D\eta(V)|\Gamma|^2\dd\mu_g\right).
\end{equation}
The constant can depend on the selected density radius, the fixed family and the fixed strip, but is independent of how close the temporal support is to the singular face. No uniformity over all positive-volume choices of $Y_0$ is asserted.
\end{theorem}
\begin{proof}
Select uniform crossing bounds and cutoffs before applying Lemma \ref{lem:cone}. Set $Z=w/b$, $q=|Z|^2$ and define $S(X)=X+g(X,Z)K$ for screen vectors $X$. Then $S(X)$ lies in $T^\perp\cap\ker\dd V$ and $g(S(X),S(X'))=g(X,X')$. Use the pullback $\psi=\varphi(V,Y)$ of the cone in \eqref{eq:cone}; $K\psi=0$, $|D_{\Hh}\psi|\le c M$. Define a self-adjoint screen endomorphism $Q$ and a spacetime vector field $W$ by
\begin{equation}\label{eq:current}
 Q=-\frac{\psi C}{\sqrt{1+|C|^2}},\qquad
 W=S\left(\frac{QZ}{\sqrt{1+q}}\right).
\end{equation}
The choices in \eqref{eq:current} serve three purposes. The map $S$ identifies the screen with a subspace of the observer rest space, the factor $(1+q)^{-1/2}$ prevents a large transverse velocity from making the test unbounded, and the negative sign in $Q$ pairs with the $-C$ term in the derivative of $Z$. In particular $|W|_T\le\psi$ and $W(V)=0$. The latter identity will remove the derivative of every temporal cutoff. Since $\psi\le F_0(V,Y)\le c(1+|C|)$, the chain rule and \eqref{eq:local} give
\begin{equation}\label{eq:dQ}
 |Q|\le\psi,\quad |D_K Q|\le c\psi,\quad
 |D_{\Hh}Q|\le c(M+|D_{\Hh}C|).
\end{equation}
The derivative of $C\mapsto C/\sqrt{1+|C|^2}$ has operator norm at most $(1+|C|^2)^{-1/2}$. These chain rules are valid in the angular weak sense for the cone. They require no time Lipschitz bound: since $K(V)=0$ and $KY=0$, the pullback $\psi$ is constant along $K$, and its other differentiated directions are angular. A direct distributional justification for this partial regularity is given below.

Here is the full divergence calculation. At a point choose an orthonormal screen frame $E_i$ whose projected covariant derivatives vanish at that point (in all spacetime directions). Put $S_i=S(E_i)$, $k=K/b$, $Z_i=g(E_i,T)/b$. By \eqref{eq:frame},
\begin{align*}
 \nabla_{E_i}E_j&= C_{ij}K+B_{ij}L,& \nabla_K E_j&=\theta_j K,\\
 S_i\log b&=\tau_i-(BZ)_i-g(k,\nabla_{S_i}T),\\
 S_i Z_j&=-C_{ij}-(\bar b/b)B_{ij}-Z_i\theta_j-Z_j\tau_i
       + Z_j(BZ)_i+b^{-1}g(S_j,\nabla_{S_i}T),\\
 \diver S_i&=-\tau_i+Z_i\operatorname{tr} B+g(S_i,\nabla_kT).
\end{align*}
For the last identity $\diver E_i=\theta_i-\tau_i$, $\diver K=\operatorname{tr}B$, and $K Z_i=-\theta_i+g(S_i,\nabla_kT)$. For an independent check of the signs, differentiate $b=-g(K,T)$ and $bZ_j=g(E_j,T)$ in the $S_i$ direction. The first gives $S_i b=b\tau_i-b(BZ)_i-g(K,\nabla_{S_i}T)$; the second gives $S_i(bZ_j)=-bC_{ij}-\bar b B_{ij}-bZ_i\theta_j+g(E_j,\nabla_{S_i}T)$. Subtract $Z_j S_i b$ and use $E_j+Z_jK=S_j$ to obtain the stated $S_iZ_j$ identity. The observer error contains no uncontrolled boost because $S_j$ is a unit rest-space vector. Likewise $K(bZ_i)=-b\theta_i+g(E_i,\nabla_KT)$ and $Kb=-g(K,\nabla_KT)$ yield the stated $KZ_i$. The $S_i$ are unit vectors in the observer rest space, and $|k|_T=\sqrt2$. On a fixed positive compact $b$ range the identity $2b\bar b=1+b^2q$ therefore gives errors after $-C_{ij}$ bounded by $c(1+q+|\Gamma|)$ in $S_i Z_j$, and a bound $c(1+\sqrt q+|\Gamma|)$ for $\diver S_i$ and $S_i\log b$.

The $Z$-derivative of $Z/\sqrt{1+q}$ is $I/\sqrt{1+q}-Z\otimes Z/(1+q)^{3/2}$. In the divergence of \eqref{eq:current}, derivatives of $Q$ contribute at most $c(|D_{\Hh}Q|+\sqrt q|D_K Q|)$, using $S_i=E_i+Z_iK$. More explicitly, with $R(Z)=Z/\sqrt{1+q}$, one has $|R|\le1$, $\|D_ZR\|\le(1+q)^{-1/2}$ and $|Z|\le\sqrt q$. Thus the $O(1+q)$ part of $S_i Z_j$ costs only $O(1+\sqrt q)$ after multiplication by $D_ZR$, while the connection part costs $O(|\Gamma|)$. The $D_K Q$ term and the divergence of the moving frame cost $O(\psi(1+\sqrt q+|\Gamma|))$. For the $b$ cutoff, $W(\log b)=\sum_i(QR)_i S_i\log b$ obeys the same bound; the longitudinal cutoff uses $S_i(u)=Z_i/a$. These estimates hold on the entire fixed $b$ range, not just on the uniformly controlled crossing family. The displayed frame identities give exactly
\begin{align}
 \diver W&=-\frac{\operatorname{tr}(QC)}{\sqrt{1+q}}
      +\frac{g(CZ,QZ)}{(1+q)^{3/2}}+\mathcal E,\label{eq:divW}\\
 |\mathcal E|&\le c\left[\psi(1+\sqrt q+|\Gamma|)+M+|D_{\Hh}C|\right].\nonumber
\end{align}
Substitute $Q$ to get the nonnegative principal term
\begin{equation}\label{eq:positive}
 \frac{\psi\big((1+q)|C|^2-|CZ|^2\big)}{\sqrt{1+|C|^2}(1+q)^{3/2}}
 \ \ge\ \frac{\psi |C|^2}{\sqrt{1+|C|^2}(1+q)^{3/2}}.
\end{equation}
This inequality is essential on the whole support, not merely on the selected tube. On the uniform family, $q$ is bounded and $|C|^2/\sqrt{1+|C|^2}\ge |C|-1$, so the principal term is at least $c_E^{-1}\psi F_0(V,Y)-c_E\psi$. The current satisfies $W(V)=0$, $|W(u)|\le c\psi\sqrt q$ and $|W\log b|\le c\psi(1+\sqrt q+|\Gamma|)$ on the compact $b$ range.

For clarity we justify the integrations in the unknown chart. The fixed chart and reference margins selected before the cone construction ensure that the closure of the late tube is compact in the ambient extension chart (it may contain graph points): the base labels lie in a compact subbox, graph heights stay in a compact subinterval, and the late tube is uniformly separated from the graph-chart bottom. Take nonnegative smooth chart cutoffs supported away from the bottom and lateral edges and equal to one on that closure; take a compact interior longitudinal reference cutoff and a compact positive $b$ cutoff equal to one on its ranges. All these cutoffs are fixed independently of $\eta$. Multiply their product by $\eta(V)$ and integrate \eqref{eq:divW} by parts. For each fixed compact support of $\eta$ the other reference coordinates are restricted to a compact original product, so its image is compact inside the original spacetime and cannot meet the future graph. The bottom and lateral cutoffs avoid the remaining chart boundaries. For a fixed compact temporal support, the tested factors and their differentiated cutoffs are thus supported in a compact subset of the smooth original image. All smooth optical and connection factors are bounded on this subset; the angular cone is Lipschitz in the differentiated directions. In particular all pairings are finite before Young absorption. The resulting uniform estimates, not a subtraction of infinite quantities, justify exhaustion by compact temporal cutoffs.

Here is a weak formulation which needs only the stated continuity in $V$. In a regular reference coordinate patch let $\rho$ be the smooth metric volume density. Since $W^V=0$, its divergence in distributions is
\begin{equation}\label{eq:partialdivergence}
 \diver W=\rho^{-1}\left(\partial_u(\rho W^u)
                 +\sum_{A=1}^{m}\partial_{y^A}(\rho W^A)\right).
\end{equation}
For each fixed $V$ the cone pullback is locally Lipschitz in $(u,y)$; the chain rules used above therefore hold almost everywhere on that slice. On a compact regular product their bounds are integrable uniformly in $V$. Slice integration by parts and Fubini prove \eqref{eq:partialdivergence} and the integrated form of \eqref{eq:divW}. A finite smooth partition of unity handles the angular atlas. Equivalently one can smooth only in the angular label and pass to the limit. In particular $W(\eta(V))=0$ exactly; no derivative of the test in the singular direction occurs, even if $F_0$ has no such derivative. Cutoff errors are controlled by the displayed bounds for $W,W(u),W\log b$.

On the fixed $b$ range, $q=(2b\bar b-1)/b^2\le cT(u)$. The total increase of $u$ on each chart vertical in the full reference product is bounded by $U_*$. Fubini, with the bounded chart lapse and volume density, therefore gives $\int_{\{b\text{ in range}\}}q\dd\mu_g\le C$. This controls $\sqrt q$ in $L^2$, even though no uniform boost bound is imposed off the selected family. Integrating $M+|D_{\Hh} C|$ on the larger reference strip costs a fixed finite constant. Using nonnegativity \eqref{eq:positive} on the rest of the support, and substitution from chart time to $V$ on the uniform family (the Jacobian and density have two-sided bounds there), gives
\begin{equation}\label{eq:pairing}
 \int\eta(V)\int_E F_0(V,Y(V,z))\varphi(V,Y(V,z))\dd z\dd V
 \le C+C\int_D\eta\psi(1+\sqrt q+|\Gamma|)\dd\mu_g.
\end{equation}
To be explicit, let $D_b$ be the intersection of the fixed overlap $D$ with a compact positive $b$ range containing the support of the $b$ cutoff and its derivative. All terms involving $\sqrt q$ can be integrated on $D_b$ alone; on $D\setminus D_b$ they are assigned zero. The bound $\int_{D_b}q\dd\mu_g\le C$ follows by Fubini on the original verticals even if their intersections with $D_b$ are disconnected: the sum of the increases of the monotone coordinate $u$ over those pieces cannot exceed $U_*$. For the dual estimate of $\psi$ one may use the entire fixed overlap $D$, because $\psi$ is an initial-label pullback and its estimate does not involve the boost. In the exchanged frame the same argument uses the monotone coordinate $V$ in place of $u$. Thus enlarging $D$ for the dual estimate never extends the boost bound to a region where the $b$ cutoff is absent. The lower-order $\int\eta\psi$ term on the uniform tube is absorbed in the same right side by the same substitution. The family and its terminal measure are fixed before choosing the cone; no restriction depending on $\eta$ is made.

Define $I_\eta=\int\eta\int_F F_0\varphi\dd\nu\dd V$. The angular Lipschitz constant of $F_0\varphi$ is at most $c M(V)^2$, since both factors are bounded by $cM$ and Lipschitz with constant $cM$. The label rate \eqref{eq:labels} and the last moment of \eqref{eq:local} replace the moving label in \eqref{eq:pairing} by the terminal label with a uniformly bounded absolute error. The reference product density and the slice comparison for $Y$, followed by \eqref{eq:dual}, yield
\[
 \int_D\eta\psi^2\dd\mu_g\le C I_\eta.
\]
Cauchy--Schwarz in \eqref{eq:pairing} and the uniform $L^2$ bound for $\sqrt q$ now imply
\[
 I_\eta\le C+C I_\eta^{1/2}
           \left(1+\left(\int_D\eta|\Gamma|^2\dd\mu_g\right)^{1/2}\right).
\]
Young's inequality proves $I_\eta\le C(1+\int_D\eta|\Gamma|^2\dd\mu_g)$. Since $\varphi=F_0$ on $J$ and $\nu\ge d_0\mu_h$ there, this gives \eqref{eq:quant}. All constants from the cone estimate may depend on the fixed $J,d_0$ and density radius. If the infinite-energy set had positive $\nu$ measure, choose $Y_0$ contained in that set with positive volume and a positive lower density for $\nu$; such a set exists by absolute continuity. Exhaust the late interval by compact temporal cutoffs tending to one, and apply Fatou and Tonelli. The integral over the positive-volume $J\subset Y_0$ would be infinite, contrary to \eqref{eq:quant}. This proves \eqref{eq:necessary}.
\end{proof}

\begin{theorem}\label{thm:localp}
Fix $1<p\le2$ and retain all optical, label, envelope and time-moment hypotheses \eqref{eq:local}. Suppose the original-side connection in the candidate chart belongs to $L^p$. For every uniform localized crossing family $E$ and its terminal measure $\nu$,
\begin{equation}\label{eq:necessaryp}
 \int^{V_*}F_0(V,y)^p\dd V<\infty
 \quad\text{for $\nu$-almost every }y.
\end{equation}
For each positive-volume density set $Y_0$ as in Theorem \ref{thm:local}, one can choose a compact positive-volume $J\subset Y_0$ such that
\begin{equation}\label{eq:quantp}
 \int\eta(V)\int_JF_0(V,y)^p\dd\mu_h\dd V
 \le C_{p,E,J,d_0}\left(1+\int_D\eta(V)|\Gamma|^p\dd\mu_g\right)
\end{equation}
for every compact temporal cutoff $0\le\eta\le1$ in the common late interval. The tested region and constant are independent of the cutoff's distance from the singular face.
\end{theorem}
\begin{proof}
The observer and label arguments require only $\Gamma\in L^1$, so they apply here. Choose the same fixed family, density set, cone $\varphi$, and chart, longitudinal and $b$ cutoffs as in the quadratic proof. Replace its scalar weight by
\[
 \psi=A_p(\varphi(V,Y)),
 \qquad Q=-\frac{\psi C}{\sqrt{1+|C|^2}},
 \qquad W=S\left(\frac{QZ}{\sqrt{1+q}}\right).
\]
The inequalities $A_p(t)\le t$ and $A'_p(t)\le1$ give
\[
 K\psi=0,\quad |D_{\Hh}\psi|\le CM,\quad
 \psi\le\varphi(V,Y)\le F_0(V,Y)\le C(1+|C|).
\]
Consequently \eqref{eq:dQ}, the divergence identity \eqref{eq:divW}, its nonnegative principal term \eqref{eq:positive}, and the fixed-cutoff estimates hold with this new $\psi$. These are pointwise or distributional calculations; none requires an $L^2$ norm of the connection. The slice formulation \eqref{eq:partialdivergence} also applies since $A_p$ has bounded derivative at zero. On the selected tube the principal term is at least $c_E^{-1}\psi F_0-C_E\psi$.

The global boost integral from the quadratic argument was obtained by monotonicity of $u$, not by a connection estimate: $\int_Dq\dd\mu_g\le C$ on the fixed $b$ range. Since $p\le2$,
\begin{equation}\label{eq:boostp}
 \int_Dq^{p/2}\dd\mu_g
 \le \mu_g(D)^{1-p/2}\left(\int_Dq\dd\mu_g\right)^{p/2}<\infty.
\end{equation}
Thus $1+\sqrt q\in L^p$ on this range. Integration of the current, with the same compact reference supports, gives
\[
 \int\eta\int_E F_0(V,Y(V,z))A_p(\varphi(V,Y(V,z)))\dd z\dd V
 \le C+C\int_D\eta\psi(1+\sqrt q+|\Gamma|)\dd\mu_g.
\]
Set
\[
 I_\eta=\int\eta(V)\int_FF_0(V,y)A_p(\varphi(V,y))\dd\nu(y)\dd V.
\]
The angular Lipschitz constant of $F_0A_p(\varphi)$ is at most $CM^2$, using $A_p(\varphi)\le\varphi\le CM$ and $A_p'\le1$. The original moment $\int(V_*-V)M^2<\infty$ therefore controls the error in replacing moving labels by terminal labels. This is the same moment as in the quadratic theorem; a bound by $CM^p$ is not assumed. The reference slice comparison and Lemma \ref{lem:coneweight} imply
\[
 \int_D\eta\psi^{p'}\dd\mu_g\le C I_\eta.
\]
H\"older's inequality with exponents $p',p$ and \eqref{eq:boostp} now give
\[
 I_\eta\le C+C I_\eta^{1/p'}
 \left(1+\left(\int_D\eta|\Gamma|^p\dd\mu_g\right)^{1/p}\right).
\]
Young's inequality absorbs half of $I_\eta$ and yields
$I_\eta\le C_p(1+\int_D\eta|\Gamma|^p\dd\mu_g)$.
On $J$, $\varphi=F_0$ and $\nu\ge d_0\mu_h$. Hence $I_\eta$ controls the integral of $G_p(F_0)$ on $J$. The last inequality in \eqref{eq:weightinequalities}, the finite length of the late interval, and the finite volume of $J$ give \eqref{eq:quantp}.

If the infinite-$p$-energy set had positive $\nu$ measure, choose $Y_0$ inside that set with a positive lower density for $\nu$, as in the quadratic proof. Fatou and Tonelli applied to cutoffs exhausting the late interval would make the left side of \eqref{eq:quantp} infinite, while $\Gamma\in L^p$ bounds its right side. This proves \eqref{eq:necessaryp}.
\end{proof}

\begin{remark}\label{rem:prange}
The lower-exponent theorem uses exactly the existing optical hypotheses. Its restriction $p\le2$ comes from \eqref{eq:boostp}: the available off-tube control is $q\in L^1$. This argument gives no bound for $q^{p/2}$ when $p>2$. We therefore do not infer the analogous $p>2$ local transfer statement from the same inputs. Exclusion at a larger Sobolev exponent can still follow from exclusion at a smaller one by finite-volume inclusion.
\end{remark}

\begin{corollary}\label{cor:endpoints}
Under Theorem \ref{thm:localp}, with fixed $1<p\le2$, define the measurable finite-energy set
\[
 Z_p=\left\{y\in F:\int_{V_0}^{V_*}F_0(V,y)^p\dd V<\infty\right\}.
\]
For every uniform crossing family $E$ with terminal-label map $Y_\infty$,
\begin{equation}\label{eq:endpointsupport}
 |\{z\in E:Y_\infty(z)\notin Z_p\}|=0,
 \qquad |E|=\nu(Z_p)\le c_E\mu_h(Z_p).
\end{equation}
In particular, a volume-null finite-energy set cannot receive a positive-measure crossing family.
\end{corollary}
\begin{proof}
Tonelli makes the energy and $Z_p$ measurable. Theorem \ref{thm:localp} says $\nu(F\setminus Z_p)=0$. Use the defining pushforward identity for $\nu$, its mass $|E|$, and the domination $\nu\le c_E\mu_h$ from Lemma \ref{lem:labels}.
\end{proof}

\begin{remark}\label{rem:partialangular}
If divergence is known only on a positive-volume angular set $A$, the conclusion is that the terminal distribution of each tested family gives $A$ measure zero. That statement alone does not exclude an extension whose crossing endpoints lie in $F\setminus A$. The almost-everywhere divergence in the global theorem is used precisely to eliminate this alternative. Conversely, the existence of finite-energy labels is only a necessary condition for such endpoints; no extension construction follows from it.
\end{remark}

\begin{theorem}\label{thm:geometric}
Let a smooth Lorentzian metric on $(0,U_*)\times(0,V_*)\times F$, with $F$ a compact $m$-manifold without boundary and $0<U_*,V_*<\infty$, satisfy \eqref{eq:metric} and \eqref{eq:global} with the stated uniform metric and shift bounds. On each compact interior opposite strip, assume the label hypotheses of Lemma \ref{lem:labels} and all the local hypotheses \eqref{eq:local}. Assume these local hypotheses in both optical directions, using the exchanged pair $(K',L')=(a^{-1}L,aK)$ for the other face. Fix $1<p\le2$, let $F_V(V,y)$ and $F_u(u,y)$ denote the two incoming amplitudes, and suppose
\[
 \int^{V_*}F_V(V,y)^p\dd V=\infty,
 \qquad
 \int^{U_*}F_u(u,y)^p\dd u=\infty
\]
for $\mu_h$-almost every initial label on the corresponding face. Then the full open product has no future continuous extension with original-side $L^p$ connection in a relatively compact future graph chart. In particular it has no future $C^0\cap W^{1,s}_{\loc}$ extension for $p\le s\le\infty$.
\end{theorem}
\begin{proof}
Global hyperbolicity and the graph construction are justified in Lemma \ref{lem:labels}. A candidate extension therefore yields a positive-measure uniform family of observers by Lemma \ref{lem:momentum}. The two-speed volume estimate in Lemma \ref{lem:labels} rules out a positive-measure corner family and leaves a positive-measure family on one open face, with the other coordinate confined to a compact interior interval. Corollary \ref{cor:endpoints} applied in that direction would force $|E|\le c_E\mu_h(Z_p)=0$, a contradiction. The final assertion follows from $L^s\subseteq L^p$ on the finite-volume chart and the connection formula for a continuous nondegenerate $W^{1,s}$ metric. This argument uses no field equation and no dimension-specific screen identity.
\end{proof}

\begin{remark}\label{rem:dimension}
The cone argument uses volume doubling on a compact Riemannian manifold; the optical calculation uses only self-adjointness of $B,C$ and the inequality $|CZ|^2\le|C|^2|Z|^2$. The corner comparison remains $O(\epsilon)$ versus $O(\epsilon^2)$ in every screen dimension. These facts justify the dimension range of Theorem \ref{thm:geometric}. The next section verifies its hypotheses only for the four-dimensional vacuum developments covered by Luk's theorem. No vacuum evolution statement in another dimension follows without new PDE estimates.
\end{remark}

\subsection*{An explicit model and the quadratic threshold}
The following model checks the hypotheses by direct computation and shows why a global future obstruction needs information at both faces. It is an optical model, not a vacuum solution.

\begin{proposition}\label{prop:model}
Let $(F,h)$ be a compact Riemannian $m$-manifold without boundary, with $m\ge1$, and let $0<\beta_u,\beta_V<1$. On $(0,U_*)\times(0,V_*)\times F$, with $0<U_*,V_*<\infty$, define
\begin{equation}\label{eq:model}
 g_{\beta_u,\beta_V}=-2\,\dd u\,\dd V+r(u,V)^2 h,
 \qquad
 r(u,V)=\exp\big((U_*-u)^{\beta_u}+(V_*-V)^{\beta_V}\big).
\end{equation}
Every such metric has a future $C^0\cap W^{1,1}_{\loc}$ extension. It has a future $C^0\cap W^{1,2}_{\loc}$ extension if and only if
\begin{equation}\label{eq:modelthreshold}
 \max\{\beta_u,\beta_V\}>\tfrac12.
\end{equation}
Thus if both exponents are at most $1/2$, the quadratic obstruction holds against arbitrary extension structures, not only against extensions in the displayed coordinates.
\end{proposition}
\begin{proof}
Here $a=1$, $s=0$, $K=\partial_u$ and $L=\partial_V$. Direct differentiation of the screen metric gives
\begin{equation}\label{eq:modeloptics}
 B=-\beta_u(U_*-u)^{\beta_u-1}I,
 \quad C=-\beta_V(V_*-V)^{\beta_V-1}I,
 \quad \tau=\theta=0,\quad\alpha=0.
\end{equation}
Both optical envelopes are integrable, the screen metric is uniformly comparable with $h$, and the angular labels are $Y=y$. Moreover $D_KC=0$ and $D_{\Hh}C=0$; the exchanged derivative statements hold for $B$. On every compact opposite strip the regular optical endomorphism is bounded. Take
\[
 F_V(V,y)=\sqrt m\,\beta_V(V_*-V)^{\beta_V-1},
 \qquad F_u(u,y)=\sqrt m\,\beta_u(U_*-u)^{\beta_u-1}.
\]
Their angular Lipschitz constants vanish. The respective envelopes $1+F_V$ and $1+F_u$ are nondecreasing and integrable, and \eqref{eq:momentbound} supplies the time moments. Their squared integrals diverge exactly when $\beta_V\le1/2$ and $\beta_u\le1/2$, respectively, since $\int_0^\epsilon t^{2\beta-2}\dd t=\infty$ exactly in that range. If both exponents are at most $1/2$, Theorem \ref{thm:geometric} excludes every candidate future extension of the stated quadratic class.

For existence in the first-order integrable class, extend $r$ by
\[
 \widetilde r(u,V)=\exp\big(|U_*-u|^{\beta_u}+|V_*-V|^{\beta_V}\big)
\]
to a slightly larger rectangle. This is continuous and positive; its first weak derivatives are locally integrable because $\beta_u,\beta_V>0$. The reflected metric $-2\,\dd u\,\dd V+\widetilde r^2h$ is nondegenerate and in $W^{1,1}_{\loc}$. It extends across both future faces.

If $\beta_u>1/2$, extend only through the $u$-face, on $(0,U_*+\epsilon)\times(0,V_*)\times F$, by replacing the first power in \eqref{eq:model} by $|U_*-u|^{\beta_u}$. Every compact subset of this larger manifold stays away from $V=V_*$, so the $V$ derivatives are locally bounded; the $u$ derivative is locally square integrable because $2\beta_u-2>-1$. This gives a future $C^0\cap W^{1,2}_{\loc}$ extension of the entire original product. If $\beta_V>1/2$ the exchanged construction applies. These constructions and the preceding obstruction prove \eqref{eq:modelthreshold}.
\end{proof}

In particular, one divergent initial square-energy integral cannot by itself rule out all future extensions of the full product: the other face may admit the explicit extension above. The lower-exponent criterion now also determines the full spectrum for a range of these models.

\begin{corollary}\label{cor:powerspectrum}
For a smooth original metric $g$, write
\[
 \mathcal S^+(g)=\{s\in[1,\infty]:
   g\text{ has a future }C^0\cap W^{1,s}_{\loc}\text{ metric extension}\}.
\]
In Proposition \ref{prop:model}, if $\beta_{\max}=\max\{\beta_u,\beta_V\}\le1/2$, set $p_*=1/(1-\beta_{\max})$. Then
\begin{equation}\label{eq:powerspectrum}
 \mathcal S^+(g_{\beta_u,\beta_V})=[1,p_*).
\end{equation}
More generally, for every $1<s\le2$ the power model has a future $C^0\cap W^{1,s}_{\loc}$ extension if and only if $\beta_{\max}>1-1/s$.
\end{corollary}
\begin{proof}
At either face the only singular first derivative is a bounded nonzero factor times $x^{\beta_i-1}$. Its $s$th power is integrable precisely when $s(\beta_i-1)>-1$. Reflection through a face satisfying that strict inequality therefore constructs the extension. If both faces fail the inequality and $1<s\le2$, the two optical amplitudes in \eqref{eq:modeloptics} have divergent $s$-energy at every label; Theorem \ref{thm:geometric}, with $p=s$, excludes every alternative extension structure. For \eqref{eq:powerspectrum}, the critical $p_*$ is in $(1,2]$, and both amplitudes fail to be in $L^{p_*}$. Apply the same theorem at $p=p_*$ to exclude all $s\ge p_*$, including $s>2$ and $s=\infty$, by finite-volume inclusion. Reflection at a face with exponent $\beta_{\max}$ supplies every $1\le s<p_*$.
\end{proof}

\begin{proposition}\label{prop:logspectra}
Let $(F,h)$ be a compact Riemannian manifold without boundary, of dimension $m\ge1$. Every prescribed $p_*\in(1,2)$ admits smooth interior optical product metrics with either of the exact future spectra
\begin{equation}\label{eq:logspectra}
 \mathcal S^+(g)=[1,p_*)\qquad\text{or}\qquad
 \mathcal S^+(g)=[1,p_*].
\end{equation}
There are also such metrics with $\mathcal S^+(g)=\{1\}$.

Explicitly, choose real numbers $b_u,b_V$ and a sufficiently small $\delta>0$. For $0<x<\delta$, set
\begin{equation}\label{eq:logprofiles}
 f_i(x)=x^{-1/p_*}[\log(e/x)]^{-b_i},\qquad
 H_i(x)=\int_0^x f_i(t)\dd t,
 \qquad i\in\{u,V\}.
\end{equation}
For $0<U_*,V_*<\delta$ use
\[
 g=-2\,\dd u\,\dd V+
 \exp\big(2H_u(U_*-u)+2H_V(V_*-V)\big)h.
\]
Its spectrum is the closed interval in \eqref{eq:logspectra} if and only if
$\max\{b_u,b_V\}>1/p_*$; otherwise it is the open interval. For the singleton spectrum replace the two profiles by
\begin{equation}\label{eq:unitthreshold}
 f_i(x)=\frac{1}{x[\log(e/x)]^{b_i}},\qquad b_u,b_V>1,
 \qquad H_i(x)=\frac{[\log(e/x)]^{1-b_i}}{b_i-1}.
\end{equation}
These statements concern explicit geometric metrics; no vacuum equation is imposed.
\end{proposition}
\begin{proof}
All profiles are positive, smooth for $x>0$ and integrable at zero. Choose $\delta$ small enough that each $f_i(x)$ is nonincreasing as $x$ increases. This is possible because the logarithmic derivative of the first profile is
\[
 \frac{f_i'(x)}{f_i(x)}
 =\frac{-1/p_*+b_i/\log(e/x)}{x},
\]
which is negative for sufficiently small $x$; for \eqref{eq:unitthreshold}, replace $1/p_*$ by $1$. The warp factor is continuous, positive and bounded above and below even at the future faces. With $a=1$, $s=0$ and $Y=y$, direct differentiation gives
\[
 B=-f_u(U_*-u)I,\qquad C=-f_V(V_*-V)I,
 \qquad\tau=\theta=0,\quad\alpha=0,
 \quad D_KC=D_{\Hh}C=0,
\]
and the exchanged derivative statements. Thus all geometric hypotheses hold: the global envelopes are integrable, regular opposite-strip coefficients are bounded, and $M=1+\sqrt m\,f_i$ is nondecreasing toward the corresponding face. Formula \eqref{eq:momentbound} verifies the required moment.

For \eqref{eq:logprofiles}, elementary power and logarithmic integration gives
\[
 f_i\in L^s(0,\delta)\quad\Longleftrightarrow\quad
 \begin{cases}
 \text{always},&1\le s<p_*,\\
 b_i p_*>1,&s=p_*,\\
 \text{never},&p_*<s<\infty.
 \end{cases}
\]
At the critical exponent the substitution $t=\log(e/x)$ reduces the integral to a constant multiple of $\int^\infty t^{-b_i p_*}\dd t$. Away from that exponent a strict power of $x$ determines convergence, regardless of the logarithm.

Whenever one profile belongs to $L^s$, reflect $H_i$ in its face by replacing its argument by the absolute value. The other optical variable remains in its original open interval. On every compact subset of this larger manifold the other profile is smooth and bounded; the reflected metric has locally $L^s$ first derivatives and gives a future extension. In particular all $1\le s<p_*$ are realized, and $s=p_*$ is realized precisely when at least one $b_i p_*>1$.

If both critical profiles fail to be in $L^{p_*}$, Theorem \ref{thm:geometric} at $p=p_*$ excludes an extension at that exponent. For any $s>p_*$, including $s=\infty$, choose
$p_*<q<\min\{s,2\}$, with the upper bound interpreted as $2$ when $s=\infty$. Both profiles have infinite $q$-energy, so the geometric criterion at $q$ excludes the proposed $W^{1,s}_{\loc}$ extension. This proves the exact alternatives \eqref{eq:logspectra}. The strict restriction $p_*<2$ is used in this last choice of $q$; no closed spectrum with critical exponent $2$ is inferred here.

For \eqref{eq:unitthreshold}, each profile is in $L^1$ because $b_i>1$, and in no $L^q$ with $q>1$. The displayed formula for $H_i$ follows by direct integration and tends to zero at zero. Reflecting both faces gives a continuous nondegenerate $W^{1,1}_{\loc}$ extension. For any proposed exponent $s>1$, choose $1<q\le\min\{s,2\}$ and apply the geometric criterion; both incoming $q$-energies diverge. Hence no such extension exists and the spectrum is exactly $\{1\}$.
\end{proof}

\section{Verification from the vacuum characteristic estimates}\label{sec:source}
All numbered references to Luk in this section use arXiv:1311.4970v3 (5 October 2017); this fixes the numbering of Remark 6 and the intermediate estimates. The journal version is \cite{Luk}. We record separately the precise source inputs and the conversions needed in the proof. In the gauge of \cite[Section 2.2]{Luk} one has $a=2\Omega^2$, $P=\Omega e_3$, $L=\Omega e_4$, and $K=e_3/(2\Omega)$, with $g(e_3,e_4)=-2$. The source's incoming and outgoing shear and trace fields are denoted $\underline\chi,\chi$. Their indices are raised by the screen metric when interpreted as endomorphisms.

\begin{proposition}\label{prop:sourceglobal}
For the full product of \cite[Theorems 2 and 5]{Luk}, the assumptions \eqref{eq:metric}--\eqref{eq:global} hold. On each compact opposite strip the labels transported to the incoming initial cut satisfy the hypotheses of Lemma \ref{lem:labels}, in either direction.
\end{proposition}
\begin{proof}
The metric bounds and continuity follow from \cite[Propositions 1, 2 and 4]{Luk}. The uniform coordinate angular $H^4$ bounds in the proof of Theorem 3 (Section 9, p.~53), on the transported fixed atlas, imply bounded first and second coordinate derivatives of $\Omega,\gamma,s$ on relatively compact patches by the two-dimensional Sobolev embedding. These are $H^4$, not pointwise fourth-derivative bounds. In the source notation
\[
 B=(2\Omega)^{-1}\underline\chi^\sharp,\qquad C=\Omega\chi^\sharp,
 \qquad \alpha=4\Omega\omega,
 \quad\tau=\zeta-\nabla\log\Omega=-\underline\eta,
 \quad\theta=\eta^\sharp.
\]
The torsion identities follow from (5), (7) and $g(e_3,e_4)=-2$; in particular no singular derivative of the lapse in the $K$ direction enters $\theta$. Source (15)--(16), Theorem 5 and Remark 7 control the two weighted mixed norms with the supremum in the opposite optical parameter taken \emph{before} integration (Remark 8). With the uniform screen Sobolev estimate (Proposition 7) and $\int f_i^{-2}<\infty$, Cauchy--Schwarz gives
\begin{align*}
 &\int_0^{U_*}\sup_{V,y} (|\underline\chi|+|\underline\omega|)\dd u<\infty,\\
 &\int_0^{V_*}\sup_{u,y} (|\chi|+|\omega|)\dd V<\infty,
 \qquad \sup_{u,V,y}(|\eta|+|\underline\eta|)<\infty.
\end{align*}
These directly give the separated envelopes $H_u,H_V$ in \eqref{eq:global}; no pointwise envelope by $f_i^{-2}$ for the \emph{evolved} tensors is needed in this global step.

The same source estimates also control the first angular derivative in the stronger mixed order:
\[
 \int_0^{U_*}\sup_{V,y}|\nabla\underline\chi|\dd u<\infty,
 \qquad \int_0^{V_*}\sup_{u,y}|\nabla\chi|\dd V<\infty.
\]
Indeed the $H^3$ screen norm controls the pointwise first angular derivative, and the sum of the weighted norms through order three in Theorem 5 controls its mixed norm by Cauchy--Schwarz with $\int f_i^{-2}$. The bounded metric, inverse, lapse and their first angular derivatives allow the same integral estimates after converting tensor components to the fixed angular atlas. This is an integral bound, not a uniform pointwise bound up to the opposite singular face. The original local transfer uses only the previously stated hypotheses.

For the $V$-face use $Y=\Phi_{u,V}^{-1}(y)$, where $\Phi_{u,V}$ is the angular flow at fixed $V$ of the shift $s$ from $u=0$. It solves $P Y=0$. The source shift equation (37) and the bounded torsion and lapse yield a bounded $\partial_Vs$ (in its gauge); the first angular derivative of $s$ is bounded by the coordinate estimates in Section 9, also used explicitly in the proof of Proposition 34. The flow integral equation and Gronwall give uniformly bi-Lipschitz slice maps and uniform Lipschitz dependence in $u,V$ in angular distance. Their inverse maps have the same properties. This is a statement on the fixed smooth compact sphere; use finitely many local charts or the invariant distance estimates for the flow. Thus $Y$ has the required derivative and slice bounds. On exchanging the directions the initial label on $V=0$ is the source's angle $y$, constant along $L=\partial_V$; no derivative of an inverse transition at the singular boundary is involved. The velocity estimate from the original gauge still bounds both optical speeds and the original angular speed. This verifies the label hypotheses in both directions. For the exchanged local current, $B'=C/a$ is bounded on every compact $V$-strip by the exchanged form of (58), and $\tau',\theta'$ are bounded by the formulas above and the angular lapse bound. Its nonaffinity coefficient is $\alpha'=-P\log a=4\Omega\underline\omega$, with the corresponding separated $L^1$ envelope. Thus the global original-gauge observer estimates and the exchanged local hypotheses fit the same crossing family without any boundary smoothness assumption on an exchanged transition.
\end{proof}

\begin{proposition}\label{prop:sourcelocal}
On every $V$-face compact opposite strip $0\le u\le U<U_*$, define
\[
 F_0(V,Y)=|C(0,V,Y)|,\qquad M(V)=1+f_1(V)^{-2}.
\]
Then all conditions of \eqref{eq:local} are consequences of the source estimates. For the other face use $F_0(u,Y)=|(aB)(u,0,Y)|$ and $M(u)=1+f_2(u)^{-2}$ in the exchanged frame.
\end{proposition}
\begin{proof}
First, the regular opposite fields $\underline\chi,\underline\omega$ are bounded on $0\le u\le U$ by (58) of the source (its proof of Theorem 3, Section 9), since it controls up to three angular derivatives in the uniform sphere $L^2$ norm on this strip. The source's uniform torsion estimates through order three and Gauss-curvature estimate through order two (Proposition 16), by sphere Sobolev, bound $\eta,\underline\eta,\nabla\eta,\nabla\underline\eta$ and the Gauss curvature $\mathcal K$. Therefore $|B|+|\tau|+|\theta|\le c_U$.

Next we verify the pointwise lower comparison and the longitudinal derivative bound rather than infer them from generatorwise integrated divergence. Write $x=\Omega\operatorname{tr}\chi$, $t_s=\Omega\hat\chi^\sharp$, $x_o=\Omega\operatorname{tr}\underline\chi$, $t_o=\Omega\widehat{\underline\chi}^{\sharp}$. Then $C=\frac12 x I+t_s$. Substitute the Gauss equation (10) into the cross-trace equation (8) of the source. The product of opposite and singular shears cancels. Using $P\log\Omega=-2\Omega\underline\omega$ from (7) cancels the nonaffinity term in both cross equations. In projected screen derivatives this gives
\begin{equation}\label{eq:transport}
 \begin{aligned}
 P x+x_o x&=\Omega^2(-2\mathcal K+2\operatorname{div}\eta+2|\eta|^2),\\
 D_P t_s+\tfrac12 x_o t_s&=\Omega^2(\nabla\widehat\otimes\eta+\eta\widehat\otimes\eta)^\sharp
                             -\tfrac12 x t_o.
 \end{aligned}
\end{equation}
All coefficients multiplying $(x,t_s)$ and all inhomogeneities are bounded on the compact opposite strip by the preceding estimates. In a projected-parallel frame along $P$, this is an ordinary finite-dimensional affine linear system over $0\le u\le U$ with bounded coefficients. Its homogeneous fundamental matrix and inverse have uniform bounds by Gronwall, and its inhomogeneous contribution has bounded norm by variation of constants. Thus along the labels $Y$ transported by $P$,
\[
 F_0(V,Y)\le c_U(1+|C(u,V,y)|),\qquad
 |D_K C|=a^{-1}|D_P C|\le c_U(1+|C|).
\]
In particular these inequalities do not assume a bounded trace-to-shear ratio, nor do they require differentiating any curvature forcing. After interchanging the two optical functions the source's symmetric cross equations give the same conclusion for $aB$.

For the angular derivative of the actual optical tensor, the weighted first-angular-derivative norm in (15)--(16) and Theorem 5 gives
\[
 \int_0^{V_*} f_1(V)^2\sup_u\|\nabla\chi\|_{L^2(S_{u,V})}^2\dd V<\infty.
\]
The lapse and its angular derivative are bounded, and the corresponding zeroth-order weighted norm of $\chi$ is finite. Applying Cauchy--Schwarz with $\int f_1^{-2}<\infty$ and the finite opposite width and screen volume yields
\[
 \int |D_{\Hh}C|\dd\mu_g
 \le c_U\int_0^{V_*}\sup_u(\|\nabla\chi\|_{L^2(S_{u,V})}+\|\chi\|_{L^2(S_{u,V})})\dd V<\infty.
\]
This is the direct first-power angular input to \eqref{eq:dQ}. It controls the actual evolved derivative and requires no pointwise envelope for that derivative. The symmetric weighted estimate gives the counterpart for $aB=\Omega\underline\chi^\sharp$.

Finally the initial bounds of Theorem 2 give $f_1^2\|\nabla^j\chi(0,V)\|_{L^2(S_{0,V})}\le D$ for $j\le5$. Uniform screen comparison and sphere Sobolev imply $|C(0,V)|+|\nabla C(0,V)|\le cM(V)$, since $\Omega=1$ on that initial cut. The norm of a smooth tensor is locally Lipschitz even at its zeros, with $|\nabla |C||\le|\nabla C|$. Metric comparison with the fixed sphere proves the required angular Lipschitz bound on $F_0$. The source weights are positive, smooth, decreasing and have integrable inverse squares, hence $M\ge1$ is nondecreasing and integrable, with the additional time moment of \eqref{eq:local} automatic. The source's analogous initial estimates on $V=0$ apply to $aB$. All hypotheses have now been expressed in terms of the cited characteristic bounds.
\end{proof}

\begin{proposition}\label{prop:vacuumw11}
Every characteristic development in the existence class used in Theorem \ref{thm:main} has a future $C^0\cap W^{1,1}_{\loc}$ metric extension through a compact portion of either open future face. The extension need not satisfy the vacuum equations.
\end{proposition}
\begin{proof}
We work near $V=V_*$ with $u$ in a compact subinterval of $(0,U_*)$. Take a larger $0\le u\le U<U_*$ strip. Theorem 3 of \cite{Luk} gives continuous limiting coefficients and a nondegenerate limiting metric there. We verify all first coordinate derivatives; integrability of the null second fundamental forms alone would not suffice to control the shift derivative.

Use the notation of Section \ref{sec:source}, so $a=2\Omega^2$ and the source shift is our $s$. The source's uniform coordinate angular $H^4$ bounds and the two-dimensional Sobolev embedding on the fixed atlas imply bounded first and second angular derivatives of $\Omega,\gamma,s$. Its estimate (58) gives bounded $\underline\chi,\underline\omega$ on the compact opposite strip. Hence
\begin{equation}\label{eq:regularcoordinate}
 \partial_u\gamma=2\Omega\underline\chi-\mathcal L_s\gamma,
 \qquad \partial_u\Omega=-2\Omega^2\underline\omega-s^A\partial_A\Omega
\end{equation}
are bounded. These are component identities in the fixed angular charts, with $\mathcal L_s$ the angular Lie derivative.

The remaining regular derivative is $\partial_us$. Write $\zeta=(\eta-\underline\eta)/2$, with its index raised using $\gamma$. We give a direct first-derivative argument, using only the regular-direction structure equations of \cite[(7), (9), (10)]{Luk} and the estimates in Proposition \ref{prop:sourceglobal} and (58) of the source. Put
\[
 E_u(u)=1+\sup_{V,y}\bigl(|\underline\chi|+|\nabla\underline\chi|
                 +|\underline\omega|+|\nabla\underline\omega|\bigr).
\]
The same weighted angular $H^3$ estimate and Cauchy--Schwarz argument used in Proposition \ref{prop:sourceglobal} give $E_u\in L^1(0,U_*)$. Moreover, (58) of the source and sphere Sobolev bound $E_u$ on $0\le u\le U$ for each $U<U_*$.

First the regular-direction torsion equation and Codazzi equation in (9)--(10) of the source give
\[
 |D_3\underline\eta|\le C|\underline\chi|+|\underline\beta|,
 \qquad
 |\underline\beta|\le C(|\nabla\underline\chi|+|\underline\chi|),
\]
where bounded torsion factors have been absorbed into $C$. To control the other torsion, use $\eta+\underline\eta=2\dd_{\Hh}\log\Omega$. For a smooth scalar $f$ and screen field $X$, the bracket $[P,X]$ is a screen field, and
\[
 (D_P\dd_{\Hh} f)(X)
 = X(Pf)-\Omega\,\underline\chi(X,\nabla f).
\]
Indeed $D_P X=[P,X]+\Omega\underline\chi^\sharp X$ by torsion-freeness and the definition of the null second fundamental form. Applying the identity to $f=\log\Omega$, using $P\log\Omega=-2\Omega\underline\omega$, yields
\[
 D_3\dd_{\Hh}\log\Omega
 =-2\dd_{\Hh}\underline\omega
   -2\underline\omega\,\dd_{\Hh}\log\Omega
   -\underline\chi(\nabla\log\Omega,\cdot).
\]
Here $D_3=D_{e_3}$ is the projected metric connection, and $\nabla f$ in these identities denotes the screen gradient. It follows, using the uniform angular lapse bound, that
\[
 |D_3\eta|+|D_3\underline\eta|+|D_3\zeta|\le C E_u(u).
\]
Raising an index commutes with the projected metric connection. This proves the required torsion derivative estimate without commuting $D_3$ with any angular derivative. In particular it is uniformly bounded on the compact opposite strip, and has a separated integrable envelope on the full product.

To convert this to a coordinate derivative use $P=\Omega e_3=\partial_u+s$ and
\[
 D_P\partial_A=(\Omega\underline\chi_A{}^B-\partial_As^B)\partial_B.
\]
This follows from $[P,\partial_A]=-(\partial_As^B)\partial_B$ and the definition of $\underline\chi$. Thus
\begin{equation}\label{eq:torsioncoordinate}
 \partial_u\zeta^A
 =\Omega(D_3\zeta)^A-\Omega\underline\chi_B{}^A\zeta^B
   +(\partial_Bs^A)\zeta^B-s^B\partial_B\zeta^A.
\end{equation}
The uniform angular bounds, together with the preceding estimate, imply $|\partial_u\zeta^A|\le C E_u(u)$ in fixed angular charts. No $\partial_us$ occurs on the right. The source shift equation (37) is $\partial_Vs^A=-4\Omega^2\zeta^A$, with $s(u,0)=0$ in its gauge. Differentiating in the smooth interior and integrating from the regular initial cut gives
\begin{equation}\label{eq:shiftregular}
 \partial_us^A(u,V)
 =-4\int_0^V\big(2\Omega\partial_u\Omega\,\zeta^A
                      +\Omega^2\partial_u\zeta^A\big)(u,v)\dd v.
\end{equation}
By \eqref{eq:regularcoordinate}, $|\partial_u\Omega|\le CE_u(u)$ as well. Hence $\sup_{V,y}|\partial_us^A|\le CE_u(u)$ in each fixed angular patch, which is integrable in $u$ and bounded on compact opposite strips. The same shift equation bounds $\partial_Vs$. Finally
\[
 \partial_V\gamma=2\Omega\chi,
 \qquad \partial_V\Omega=-2\Omega^2\omega
\]
are integrable in spacetime volume by the separated $L^1$ envelopes already verified in Proposition \ref{prop:sourceglobal}. Coordinate and reference product volumes are comparable. We have now checked all first coordinate derivatives of $a,\gamma,s$ on the collar, including the shift derivative.

Even-reflect each of the continuous coefficients $a,\gamma,s$ across $V=V_*$ and retain the block formula \eqref{eq:metric} for the metric. This is a coefficient extension, not a pullback of the metric by a reflection. The reflected coefficients are $W^{1,1}_{\loc}$: their first derivatives are reflected integrable functions, and the matching continuous traces create no distributional jump term. Positivity of $a$ and positive definiteness of $\gamma$ persist, so the extension is Lorentzian and nondegenerate. To make the attachment precise, take the union of the original product and $I\times(V_0,V_*+\epsilon)\times F$ in the original reference coordinates, with $I\Subset(0,U_*)$ an open interval, identifying the common $V<V_*$ part by the identity. This is an open subset of a larger product manifold, so it is Hausdorff, second countable and smooth; no boundary identification with any other extension is used. The metric definitions agree on the overlap. At a face point, choose a curve with $\dot u,\dot V>0$ and $\dot y=s\dot u$ at that point; the metric makes its tangent strictly timelike, and continuity preserves this on a sufficiently short smooth crossing curve. In the exchanged case use the source gauge built with the two null directions interchanged, not a claim of boundary smoothness of the original transition. The same argument proves existence through the other open face.
\end{proof}

\section{Proof of the main results and vacuum examples}
\begin{proof}[Proof of Theorem \ref{thm:main}]
Suppose there is a future continuous extension with original-side $L^2$ connection in a future graph chart. The future graph theorem, global optical bounds (Proposition \ref{prop:sourceglobal}) and Lemmas \ref{lem:momentum}--\ref{lem:labels} provide a uniform positive-measure family approaching one open face. All other coordinates have compact interior margins on that family except the singular coordinate. Apply Proposition \ref{prop:sourcelocal} and Theorem \ref{thm:local}. If the face is $V=V_*$, the theorem gives a finite initial square-energy set of full $\nu$ measure, where $\nu$ has positive total mass and is absolutely continuous with respect to the initial area. But the initial norm $F_0$ dominates $|\hat\chi(0,V)|$ by the trace/shear orthogonal decomposition, so the first assumption of \eqref{eq:divergence} says that the finite-energy set is area null. Contradiction. For the other open face the second assumption gives the same contradiction using $aB$. The corner cannot carry a positive-measure observer family, by the two-speed volume estimate of Lemma \ref{lem:labels}; there is no additional future side of the full open product. This proves the asserted future obstruction. A continuous $W^{1,2}_{\loc}$ metric has original-side $L^2$ connection in each such relatively compact chart by the coordinate connection formula, so the claimed regularity class is included.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:mainp}]
Propositions \ref{prop:sourceglobal} and \ref{prop:sourcelocal} verify all geometric hypotheses independently of the exponent $p$. On the initial cuts $\Omega=1$, so $F_0=|C|$ and its exchanged counterpart dominate the corresponding initial shear norm. Thus \eqref{eq:divergencep} supplies both initial $p$-energy divergences in Theorem \ref{thm:geometric}. That theorem excludes a future original-side $L^p$ connection. A continuous nondegenerate $W^{1,s}_{\loc}$ metric with $s\ge p$ would give such a connection on a finite-volume candidate chart, which proves the remaining assertion.
\end{proof}

\begin{corollary}\label{cor:allp}
In the vacuum characteristic class of Theorem \ref{thm:main}, suppose both initial shear $p_n$-energies diverge almost everywhere for a sequence $1<p_n\le2$ with $p_n\downarrow1$. Then no future continuous extension has original-side connection in $L^s$ for any $s>1$. In particular no future continuous metric extension belongs to $W^{1,s}_{\loc}$ for any $s>1$.
\end{corollary}
\begin{proof}
For a proposed exponent $s>1$, including $s=\infty$, choose $n$ with $p_n\le s$. Finite-volume inclusion on the candidate graph chart would give an $L^{p_n}$ connection, contradicting Theorem \ref{thm:mainp}. Only a countable sequence of initial radiation assumptions is used.
\end{proof}

\begin{corollary}\label{cor:vacuumendpoint}
Under the hypotheses of Corollary \ref{cor:allp}, the entire vacuum characteristic product has the exact future continuous Sobolev extension spectrum
\begin{equation}\label{eq:vacuumendpoint}
 \mathcal S^+(g)=\{1\}.
\end{equation}
\end{corollary}
\begin{proof}
Proposition \ref{prop:vacuumw11} supplies a future $C^0\cap W^{1,1}_{\loc}$ extension, while Corollary \ref{cor:allp} excludes every larger exponent. The exclusion covers arbitrary smooth extension structures, and the existence construction supplies one such extension. Neither assertion imposes a field equation on the added region.
\end{proof}

\begin{proposition}\label{prop:logvacuum}
The hypotheses of Corollary \ref{cor:vacuumendpoint} are realized by nonempty families of the singular characteristic vacuum data constructed in \cite[Section 4, (20)--(22)]{Luk}. On each initial face, with increasing parameter $w\in[0,w_*)$, one may choose
\begin{equation}\label{eq:vacuumlogprofile}
 f(w)^{-2}=h(w)=\frac{c}{(w_*-w)[\log(e/(w_*-w))]^b},
 \qquad b>1,
\end{equation}
with sufficiently small $c>0$ and characteristic widths. The resulting four-dimensional vacuum developments have the spectrum \eqref{eq:vacuumendpoint}. This is a characteristic-data family, not a genericity statement for regular asymptotically flat Cauchy data.
\end{proposition}
\begin{proof}
Choose $w_*$ so that $\log(e/w_*)>b$. If $s=w_*-w$, differentiation gives
\[
 h'(w)=c s^{-2}[\log(e/s)]^{-b}
       \left(1-\frac{b}{\log(e/s)}\right)>0.
\]
Thus $f=h^{-1/2}$ is smooth, positive and decreasing as required by the source. Moreover,
\begin{equation}\label{eq:vacuumlogintegrals}
 \int_0^{w_*}f(w)^{-2}\dd w
  =\frac{c}{b-1}[\log(e/w_*)]^{1-b}<\infty,
 \qquad
 \int_0^{w_*}h(w)^q\dd w=\infty\quad(q>1).
\end{equation}
The last assertion follows by $t=\log(e/s)$: apart from a positive constant the integral is $\int^\infty e^{(q-1)t}t^{-bq}\dd t$. A concrete compatible normalization is $c=w_*[\log(e/w_*)]^b$: then $h(0)=1$ and $\int_0^{w_*}h=w_*\log(e/w_*)/(b-1)\to0$ as $w_*\to0$. With fixed smooth corner data and the angular tensor below, the weighted initial bounds in the source construction remain uniform; the widths may therefore be chosen inside its smallness regime. Taking the two widths independently sufficiently small gives the required small $\|f^{-1}\|_{L^2}$ on both faces.

For completeness the free angular data can be chosen globally and explicitly. On the unit round sphere $(\mathbb S^2,\sigma)$ let $z$ be the height function and set
\[
 A=2\operatorname{grad}_\sigma z\otimes\dd z-(1-z^2)I,
 \qquad H(w)=\int_0^w h(t)\dd t,
 \qquad \widehat\gamma(w)=\sigma\big(e^{H(w)A}\,\cdot,\cdot\big).
\]
Here $A$ is smooth, self-adjoint and trace free. Its eigenvalues are $1-z^2$ and $-(1-z^2)$, so it vanishes only at the two poles; $\det_\sigma\widehat\gamma=1$. All angular derivatives of the free conformal metric are bounded, and its $w$ derivative is $h(w)$ times a uniformly controlled angular tensor. The source's constraint construction supplies the positive scalar area factor, the traces and the remaining characteristic quantities with its stated weighted bounds. Multiplication by that scalar factor does not change the trace-free endomorphism of $\tfrac12\gamma^{-1}\partial_w\gamma$, which is exactly
\[
 \widehat\chi^{\sharp}=\tfrac12 h(w)A,
 \qquad |\widehat\chi|=\frac{h(w)}{\sqrt2}(1-z^2)
\]
on the outgoing initial face, with the corresponding incoming identity on the other. This is also the comparability asserted by source (21)--(22); immediately before (20), the source explicitly allows lower angular constants vanishing at only finitely many isolated points. The common round corner data agree because $H(0)=0$. Choose the two corner expansions to be fixed bounded constants (for example both zero) and the common corner torsion zero; these are the free corner choices in the source constraint construction, not extra terminal restrictions. In its stereographic charts the round metric is a scalar multiple of the Euclidean metric, so $H(w)A$ is precisely a symmetric trace-free logarithm of the determinant-normalized conformal metric. Its angular derivatives of every fixed order are bounded by $C\int_0^{w_*}h$, and those of its $w$ derivative by $Ch(w)$, as required by (20). In the Raychaudhuri constraint (23), the positive area factor solves a Volterra equation whose integral coefficient is bounded by $C\int_0^{w_*}(w_*-w)h(w)^2\dd w\le C(\int h)^2$ by monotonicity. In addition $\int_0^w h^2\le h(w)\int h$ controls its first derivative by $C(1+h(w))$. With $h(0)=1$, the constants in the source's estimates (26)--(31) remain bounded as the widths shrink; the constraint and corner choices therefore fit the smallness requirement of Theorem 2. To spell out the remaining unweighted hypotheses of that theorem, the angular derivatives of the coefficient $|\widehat\chi|^2/2$ in the Raychaudhuri equation are bounded by $C_N h^2$ for each fixed order $N$. Commuting the Volterra equation with angular coordinate derivatives gives the same small integral operator on the highest differentiated area factor, and lower-order forcing bounded inductively by $C_N\int_0^{w_*}(w_*-w)h(w)^2\dd w$. This yields uniform angular bounds on $\Phi$, and differentiating the integral equation in $w$ gives angular bounds $C_N(1+\int_0^w h^2)$ for $\partial_w\Phi$. For small widths $\Phi$ is bounded below, so the full null second fundamental form and its required angular derivatives are bounded by $C_N h$. In the source's outgoing affine initial gauge, its torsion transport on p.~26 is
\[
 \mathcal L_{\partial_w}\zeta+(\operatorname{tr}\chi)\zeta
 =\operatorname{div}\chi-\nabla\operatorname{tr}\chi.
\]
The Gauss equation gives the opposite trace transport there with coefficient $\operatorname{tr}\chi$ and forcing $-2\mathcal K-2\operatorname{div}\zeta+2|\zeta|^2$. In fixed angular coordinates the required differentiated coefficients of these transport equations have $w$-integrals bounded by $C_N\int h$, using the uniformly controlled screen metric. First apply Gronwall to the torsion equation through five angular derivatives (requiring six of $\chi$), then to the opposite trace equation through four derivatives, using the five torsion derivatives just obtained. The higher derivatives of $\chi$ are available since the free angular field is smooth with estimates at every fixed order. The Gauss curvature and its required derivatives follow from the metric bounds through two additional orders. Thus both unweighted families in Theorem 2 are uniformly bounded. The exact source requirements on p.~11 of arXiv:1311.4970v3 are four covariant angular derivatives of the initial torsion and four of the opposite trace, and five weighted covariant angular derivatives of the full incoming form. The five-derivative torsion estimate above is a deliberately stronger bound, used to control the divergence in the differentiated opposite-trace equation; it is not an extra hypothesis in Theorem 2. The same construction with exchanged directions supplies the second initial face. This verifies the upper hypotheses of Theorem 2 independently of the later $p$-energy divergence test; no lower bound is needed for the upper constraint estimates.

Equation \eqref{eq:vacuumlogintegrals} now gives infinite shear $q$-energy for every $q>1$ at every label except the two poles on each face. In particular the hypotheses for any sequence $p_n\downarrow1$ hold almost everywhere. Applying the cited characteristic existence theorem and Corollary \ref{cor:vacuumendpoint} proves the assertion. This construction uses the source's solved null constraints; it is not an assertion that the arbitrary warped products of Proposition \ref{prop:logspectra} solve the vacuum equations.
\end{proof}

\begin{remark}
The proof uses the two initial divergences. It does not exclude a future extension through a regular future longitudinal cut of a smaller one-sided product. Nor does it infer inextendibility from curvature blow-up alone, or require the optical functions to be $W^{2,2}$ in the extension. Extension through the regular initial cuts is outside the statement. The local theorem gives a necessary energy condition for crossings, not sufficiency for extension along finite-energy generators. We do not claim that the actual Kerr Cauchy development is represented by this product with these initial hypotheses.
\end{remark}

\subsection*{Proof dependencies and scope}
The geometric arguments in Sections \ref{sec:geometry}--\ref{sec:transfer} use no Einstein field equation. For their application to the vacuum characteristic class, the following table records the principal external inputs and their roles. All numbered references to Luk use the arXiv version specified in Section \ref{sec:source}.
\begingroup
\small
\begin{longtable}{>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.61\linewidth}}
\toprule
Step & Principal inputs \\
\midrule
\endfirsthead
\toprule
Step & Principal inputs \\
\midrule
\endhead
Future graph chart & Sbierski \cite[Proposition 2.6]{Sbierski}; global hyperbolicity in Lemma \ref{lem:labels}. \\
Vacuum metric and observer envelopes & Luk Theorems 2, 3, 5, Propositions 1, 2, 4, 7, (15)--(16), Remarks 7--8; Proposition \ref{prop:sourceglobal}. \\
Angular labels & Luk (37), Section 9, Proposition 34; Lemma \ref{lem:labels} and Proposition \ref{prop:sourceglobal}. \\
Initial-to-interior optical comparison & Luk (7)--(10), Proposition 16, (58), weighted angular estimates and Theorem 2; Proposition \ref{prop:sourcelocal}. \\
Energy obstruction & Lemmas \ref{lem:cone}--\ref{lem:coneweight}, Theorems \ref{thm:local}--\ref{thm:localp}, Corollary \ref{cor:endpoints}, Theorem \ref{thm:geometric}; proved here. \\
First-order integrable extension & Luk (7), (9), (10), (37), (58), separated $L^1$ envelopes; Proposition \ref{prop:vacuumw11}, including \eqref{eq:torsioncoordinate}--\eqref{eq:shiftregular}. \\
Actual vacuum examples & Luk Section 4, (20)--(31), and Theorem 2; Proposition \ref{prop:logvacuum}. \\
\bottomrule
\end{longtable}
\endgroup
The geometric criteria are self-contained apart from the cited future graph theorem and standard analysis. No unpublished auxiliary theorem, assumption on an extended optical function, or regular boundary identification is used. The conclusions are not a general Kerr censorship theorem, nor a sufficiency criterion based on individual finite-energy generators.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author takes responsibility for the content of the manuscript.

\end{document}